\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsfonts,amsmath,amsthm}
\usepackage{anysize}
\usepackage{color,mathrsfs,txfonts,latexsym,indentfirst,microtype}
\usepackage{needspace}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
linktoc=all,
pdftitle={Recovering Riesz transform norms from finite proximity graphs},
pdfauthor={Ziming Wang},
pdfsubject={A geometric criterion on complete Riemannian manifolds},
pdfkeywords={Riesz transform, complete Riemannian manifold, proximity graph, random sampling, spectral approximation}
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\K}{\mathbb K}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\nn}[1]{\left\|#1\right\|}

\begin{document}
\title{\bfseries\Large Recovering Riesz transform norms from finite proximity graphs%
\footnotetext{\hspace{-0.35cm}2020 \textit{Mathematics Subject Classification}.
Primary 42B20. Secondary 58J50, 60D05.\endgraf
\textit{Key words and phrases.}\ Riesz transform, complete Riemannian manifold,
proximity graph, random sampling, spectral approximation.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
{\small\textbf{Abstract}\quad
For every complete Riemannian manifold without boundary we recover the $L^p$ norm of
$d\Delta^{-1/2}$, including the value infinity, for $2\le p<\infty$.
The first formula uses finite proximity graphs with a distinguished subset of vertices.
A polynomial in a transition matrix acts on functions constant on coarse cells, and the
squared edge differences are averaged over those cells. The fine graph limit is taken
first. We give deterministic and Poisson constructions of the samples.
The same graphs work for all the indicated exponents, with no uniform lower bound on the
injectivity radius or restriction on the ends. A second sampling rule requires
only unmarked graphs at the testing stage. On the real line we show that
identifying the two scales can give a divergent test for a bounded transform.
We treat disconnected manifolds componentwise.
}
\end{minipage}
\end{center}

\begingroup
\fontsize{10pt}{12pt}\selectfont
\makeatletter
\renewcommand*\l@section[2]{%
\addpenalty{-\@highpenalty}\vskip 6pt\relax
\begingroup\bfseries\@dottedtocline{1}{0pt}{1.5em}{#1}{#2}\endgroup}
\makeatother
\tableofcontents
\endgroup

\Needspace{14\baselineskip}
\section{Introduction}
\subsection{Background and motivation}

Let $M$ be a connected complete smooth Riemannian manifold of dimension $n\ge1$,
without boundary. Write $\mu$ for volume, $d$ for the differential and
$\Delta=d^*d$ for the nonnegative scalar Laplacian. The polar decomposition
$d=\mathcal R\sqrt\Delta$ defines the Riesz transform $\mathcal R$ as a partial isometry
on $L^2$, zero on $\ker\Delta$. We seek a geometric condition for the estimate
$$
\nn{\mathcal R f}_{L^p(T^*M)}\le C\nn{f}_{L^p(M)},\quad f\in L^2(M)\cap L^p(M),
$$
particularly for $p>2$. The operator in this question goes back to
Strichartz~\cite{Str}. For an unbounded transform our convention is that the best
constant is infinity.

The effect of the ends is already visible in the Euclidean models of Carron, Coulhon
and Hassell~\cite{CCH}. Suppose that outside a compact set the manifold is a
finite disjoint union of Euclidean exteriors in dimension $n\ge3$. With at least
two such ends the range is $1<p<n$. Hassell and Sikora~\cite{HS} obtained
$1<p<\min_i n_i$ for connected sums of finitely many products
$\R^{n_i}\times K_i$ of the same total dimension, with at least two summands,
$n_i\ge3$ and $K_i$ closed and connected.
Under the global Sobolev, volume and Ricci assumptions
in~\cite[(1.13)]{He}, He~\cite[Theorem~7.7]{He} characterizes boundedness of the
original transform by $p<n$ or the existence of just one end, where $n$ is the
dimension in that result. The estimate obtained by subtracting harmonic gradients
in~\cite[Theorem~B]{He} has a different range.

Here the geometric data are samples taken with respect to volume and the adjacency
relations at prescribed distance thresholds. In particular we make no projection on
one-forms associated with the ends. Proximity graph approximation of the scalar
Laplacian has a substantial literature. Burago, Ivanov and Kurylev~\cite{BIK} studied
weighted approximations on compact manifolds. Garc\'ia Trillos, Gerlach, Hein and
Slep\v{c}ev~\cite{GT} established spectral convergence estimates for random geometric
graphs on compact submanifolds. Berry and Sauer~\cite[Appendix~A]{BS}
also treat noncompact submanifolds under uniform geometric hypotheses.
Our question involves a singular multiplier at zero
and a norm beyond the Hilbert space range. Local consistency on each fixed compact
set suffices if one tests the resulting energy at a second spatial scale.

\subsection{Main results}

Fix an origin $o\in M$. For integers $j\ge1$, let $h_j=j^{-1}$ and take nested finite
sets $X_j\subset B(o,j)$ of distinct points. Join two distinct vertices of $X_j$
when their Riemannian distance is less than $h_j$. Write $G_j$ for the resulting
simple graph. The inclusions of vertex sets are part of the data. Edges are recomputed
at each scale. Below we define a finite number $A_{k,j}(p)$ from $G_j$, the subset
$X_k\subset X_j$ and the integers $k\le j$. The formula uses no coordinates, edge
lengths or vertex volumes after these data have been given.

One sampling rule is to take a Poisson process on $M\times[0,\infty)$ with intensity
$d\mu\,dt$ and let $X_j$ be the spatial projection of its restriction to
$B(o,j)\times[0,j^{n+3}]$. The sets are almost surely finite and nested. Our
deterministic construction is given in Section~\ref{sec:sampling}.

\begin{theorem}\label{main}
For the Poisson construction, almost surely, simultaneously for $2\le p<\infty$,
\begin{equation}\label{formula}
 \nn{\mathcal R}_{p\to p}
   =\lim_{k\to\infty}\lim_{j\to\infty} A_{k,j}(p)
   =\sup_{k\ge1}\lim_{j\to\infty} A_{k,j}(p).
\end{equation}
The equalities hold in $[0,\infty]$, for both real and complex scalars with the
corresponding choice in the finite tests. They also hold for every sequence satisfying
the deterministic conditions of Definition~\ref{samples} below. Such sequences exist
on every $M$ as above.
\end{theorem}

In particular boundedness is equivalent to the existence of $C<\infty$ such that
for each $k$ the finite test is at most $C$ for all sufficiently large $j$, with
the starting index allowed to depend on $k$. The infimum of such $C$ is the norm.
The criterion involves two limits. It gives neither a stopping rule using a single
finite graph nor a classification by a finite list of curvature or volume parameters.

Theorem~\ref{rooted} replaces the subset of old vertices by a single root.
In finite volume, averaging a truncated test over all roots removes even this
mark. In arbitrary volume, Corollary~\ref{unmarked} uses a small spatial bias
and a degree cutoff in the sampling procedure. It recovers the same norm from
the adjacency matrices alone, with no matching of vertices across levels.

\subsection{Organization}
Section~\ref{sec:graphs} defines the test and proves its finite energy identity.
Section~\ref{sec:sampling} gives sufficient conditions on the point sets and constructs
them. Section~\ref{sec:convergence} proves convergence of the energy on fixed regions,
including the low frequencies. Section~\ref{sec:limit} passes from the regional
estimates to \eqref{formula}. Section~\ref{sec:separate} treats separate
graphs and gives a counterexample to the diagonal limit.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item We write $\omega_n$ for the volume of
the Euclidean unit ball and $\dist$ for Riemannian distance. We use open balls.
\item The scalar field $\K$ is $\R$ or $\C$. For a complex one-form its squared length
is the sum of the squared lengths of its real and imaginary parts.
\item For a function $u$ with specified point values let $u[j]$ be its restriction to
$X_j$. We write $\nn{\cdot}_{2,j}$ for the norm with mass $v_j$ at every vertex, where
$v_j$ is a common normalization used only in the proof.
\item The notation $O_K$ allows constants depending on a fixed compact set $K$ and its
local geometry. When testing a fixed smooth function, the constants may also depend on
its derivatives. All such estimates are uniform in $j$ for $j$ sufficiently large.
\end{itemize}

\section{The finite graph test}\label{sec:graphs}

\subsection{An averaging matrix and a polynomial}
Write $h=1/j$ and let $d_x$ be one plus the degree of $x$ in $G_j$.
Use the Metropolis weights of Xiao, Boyd and Lall~\cite[(4)]{XBL}
to define the symmetric stochastic matrix $P_j$ by
$$
 P_j(x,y)=\frac{\ind_{\{x,y\text{ adjacent}\}}}{\max\{d_x,d_y\}}\quad(x\ne y),
 \quad P_j(x,x)=1-\sum_{y\ne x}P_j(x,y).
$$
The diagonal is at least $1/d_x$. Define
\begin{equation}\label{operators}
 S_j=\frac{I+P_j}{2},\quad Q_j=\sum_{l=0}^{j^4}\frac{\binom{2l}{l}}{4^l}S_j^l,\quad
 \mathcal G_j u(x)=\frac12\left(\sum_yP_j(x,y)|Q_j u(y)-Q_j u(x)|^2\right)^{1/2}.
\end{equation}
Here and below $Q_j u(y)$ means $(Q_j u)(y)$. All coefficients in the construction
of the quadratic forms $|\mathcal G_j u(x)|^2$ are rational.

\subsection{Grouping the vertices}
Let $\mathrm d_j$ be shortest path distance in $G_j$, with value infinity between
components. For $j\ge k$ assign each vertex $x$ to a nearest centre $z\in X_k$
if $h\mathrm d_j(x,z)<1/k$. If no such centre exists leave $x$ unassigned.
Break ties in any way. Write $C_{k,j}(z)$ for the group of $z$ and $m_z$ for
its size. Each group contains its centre.

For $a\in\K^{X_k}$ let $u_a$ take the value $a_z$ on $C_{k,j}(z)$ and zero on
unassigned vertices. Define
\begin{equation}\label{test}
 A_{k,j}(p)=\sup_{a\ne0}
 \frac{\left(\sum_{z\in X_k}m_z
       \left(m_z^{-1}\sum_{x\in C_{k,j}(z)} |\mathcal G_j u_a(x)|^2\right)^{p/2}
       \right)^{1/p}}
      {\left(\sum_{z\in X_k}m_z|a_z|^p\right)^{1/p}} .
\end{equation}
If $X_k$ is empty the value is zero. The propagation in \eqref{operators} uses
the entire graph, even for an input supported in one group. Only the final
averaging and the choice of inputs use the groups.

\subsection{The energy identity}
In the proof introduce the nonnegative matrix $L_j$ and the length of the graph
gradient $D_j$ by
$$
 L_j=\frac{4(n+2)}{h^2}(I-S_j),\quad
 D_j u(x)=\left(\frac{n+2}{h^2}\sum_yP_j(x,y)|u(y)-u(x)|^2\right)^{1/2}.
$$
Let $T_j=hQ_j/(2\sqrt{n+2})$. By symmetry,
\begin{equation}\label{graphenergy}
 \mathcal G_j u=D_j T_j u,\quad
 \nn{D_j u}_{2,j}^2=\langle L_j u,u\rangle_j,\quad
 |D_j u-D_j w|\le D_j(u-w).
\end{equation}
The last inequality holds at each vertex by the reverse triangle inequality.
The factor $1/2$ in \eqref{operators} makes the normalization independent of $n$.

\begin{lemma}\label{polynomial}
The maps $\mathcal G_j$ are $1$-Lipschitz in $\nn{\cdot}_{2,j}$ and are unchanged by
adding a constant to the input. For all $u$,
$$
 \nn{\mathcal G_j(\sqrt{L_j}u)-D_j u}_{2,j}
       \le \frac{2\sqrt{n+2}}{h\sqrt{j^4+2}}\,\nn{u}_{2,j}.
$$
\end{lemma}
\begin{proof}
The eigenvalues $s$ of $S_j$ lie in $[0,1]$. For $m=j^4$ and
$c_l=4^{-l}\binom{2l}{l}$, the multiplier of $T_j\sqrt{L_j}$ is
$$
 b_j(s)=\sqrt{1-s}\sum_{l=0}^{m}c_l s^l .
$$
It lies in $[0,1]$ by the binomial series for $s<1$ and vanishes at $s=1$.
This and \eqref{graphenergy} give the contraction estimate for differences.
Constants are fixed by $S_j$ and killed by $D_j$. Also $c_l$ decreases and
$c_l\le(l+1)^{-1/2}$ by induction using $c_{l+1}/c_l=(2l+1)/(2l+2)$.
For $s<1$,
$$
 \sqrt{1-s}\,(1-b_j(s))
  =(1-s)\sum_{l>m}c_l s^l\le c_{m+1}.
$$
At $s=1$ the left side is zero. The asserted bound follows by applying
\eqref{graphenergy} to $(T_j\sqrt{L_j}-I)u$ and using the eigenvalue
$4(n+2)(1-s)/h^2$ of $L_j$.
\end{proof}

\section{Sampling by distance and volume}\label{sec:sampling}

\subsection{Local requirements}
We state the deterministic conditions used in the proof. They concern only fixed
compact sets as $j\to\infty$. Define $\mu_j=v_j\sum_{x\in X_j}\delta_x$, where
$v_j>0$, and let $h=1/j$. On any fixed compact set and for large $j$ the vectors
$$
      w_x(y)=h^{-1}\exp_x^{-1}(y)\quad(\dist(x,y)<h)
$$
are well defined by a uniform normal neighbourhood on that compact set.

\begin{definition}\label{samples}
We call the nested sets $X_j\subset B(o,j)$ admissible if some choice of $v_j$
satisfies the following conditions.
\begin{enumerate}
\item The measures $\mu_j$ converge vaguely to $\mu$. If $\mu(M)<\infty$ we also require
$\mu_j(M)\to\mu(M)$.
\item On each compact set $K$, $\sup_{x\in K}\dist(x,X_j)=o(h)$.
\item In any orthonormal frame at $x$, for each of the functions
$g(w)=1,w_\alpha,w_\alpha w_\beta$ on the Euclidean unit ball,
\begin{equation}\label{mom}
 \frac{v_j}{\omega_n h^n}
    \sum_{y\in X_j\cap B(x,h)}g(w_x(y))
  =\frac1{\omega_n}\int_{|w|<1}g(w)\,dw+o(h)
\end{equation}
uniformly over $x\in X_j\cap K$ for each fixed compact $K$.
\end{enumerate}
\end{definition}

A change of orthonormal frame takes linear combinations of the indicated moments
with bounded coefficients, so one choice per point suffices.
In particular $d_x v_j/(\omega_n h^n)=1+o(h)$ locally uniformly.

\subsection{A deterministic construction}
By completeness the closed ball of radius $j$ about $o$ is compact.
Partition $B(o,j)$ up to null sets into finitely many Borel sets $A$
of positive measure and diameter at most $h^4$. One can take a finite cover
by small balls and subtract the earlier ones in a fixed order.
Choose $v_j>0$ so small that
$$
 v_j\le h^3\min_A\mu(A),\quad
 v_j(1+\# X_{j-1})\le h^{n+4},
$$
starting with $X_0=\varnothing$. In each $A$ select $\lceil\mu(A)/v_j\rceil$
distinct new points, avoiding the old ones, and keep all old points.
This is possible since volume has no atoms.

For any compactly supported continuous test function, the new points give
a Riemann sum with relative errors at most $h^3$ in the cell masses.
The previous points have total rescaled mass at most $h^{n+4}$.
This proves vague convergence, and testing the total mass gives the
additional conclusion for finite volume. The selected points cover each
fixed compact set to within $2h^4$ for large $j$, since volume has full support.

For \eqref{mom}, on all cells wholly inside $B(x,h)$ the oscillation of
$g(w_x(y))$ is $O_K(h^3)$ by the local derivative bounds for normal coordinates.
Cells meeting both the ball and its complement contribute at most the volume of an annulus of
width $2h^4$ around radius $h$, up to the relative mass error. This is
$O_K(h^{n+3})$ by polar coordinates. The old points add $O(h^{n+4})$.
Finally the volume density in the rescaled normal coordinates is
$h^n(1+O_K(h^2))$. Dividing by $\omega_n h^n$ proves \eqref{mom}.
This construction does not require uniform geometric estimates as the
exhaustion expands.

\subsection{Poisson sampling}
\begin{proposition}\label{random}
The samples defined in the introduction are almost surely admissible
with $v_j=j^{-n-3}$.
\end{proposition}

\begin{proof}
Write $\lambda_j=1/v_j$. At level $j$ the point process has intensity
$\lambda_j\mu$ on $B(o,j)$. Its simplicity follows from the absence of atoms.
For each continuous compactly supported $\psi$, the expectation of $\mu_j(\psi)$
is eventually $\mu(\psi)$ and its variance is $v_j\int|\psi|^2\,d\mu$.
This is summable in $j$. Apply Chebyshev's inequality and Borel--Cantelli to a
countable family of tests uniformly dense on each member of a compact exhaustion,
including continuous majorants of its indicators. The latter give local mass
bounds, so approximation proves vague convergence. In finite volume the same
argument for the constant one uses expectation $\mu(B(o,j))$ and variance
at most $v_j\mu(M)$.

For a fixed compact $K$ let $\delta=h^{1+1/(2n)}$. We may cover $K$ by
$O_K(\delta^{-n})$ balls of radius $\delta/2$, each of volume at least
$c_K\delta^n$, using the local volume bounds and a maximal separated set.
The probability that some covering ball is empty is bounded by
$C_K\delta^{-n}\exp(-c_K\lambda_j\delta^n)$. Since $\lambda_j\delta^n=j^{5/2}$,
these probabilities are summable. This proves the covering condition.

It remains to check the moments at the sampled points themselves.
Choose Borel orthonormal frames on $K$ by a finite collection of local frames.
For a fixed $x\in K$ let $g_x(y)=g(w_x(y))$ inside $B(x,h)$ and zero elsewhere.
For the random sum $Y_x=\sum_{y\in X_j}g_x(y)$ and $|t|\le1$,
$$
 \log\mathbb E\exp(t(Y_x-\mathbb EY_x))
 =\lambda_j\int (e^{t g_x}-1-tg_x)\,d\mu
 \le C_K t^2\lambda_j h^n .
$$
Here $j$ is large enough that $B(x,h)\subset B(o,j)$. The equality follows
by conditioning on the Poisson number of points and integrating the independent
locations. The mean divided by $\lambda_j\omega_n h^n$ differs from the
Euclidean moment by $O_K(h^2)$. Exponential Markov bounds with
$t=\pm c_K h^{5/4}$ give
$$
 \Pr\{|Y_x-\mathbb E Y_x|>\lambda_j\omega_n h^n h^{5/4}\}
 \le 2\exp(-c'_K\lambda_j h^{n+5/2})=2\exp(-c'_K\sqrt j).
$$
Adding $x$ as one extra point changes the normalized sum by $O(j^{-3})$.

For a nonnegative measurable function $F$ of a point and a finite configuration,
conditioning on the number of points also gives
$$
 \mathbb E\sum_{x\in X_j\cap K} F(x,X_j)
 =\lambda_j\int_K\mathbb E F(x,X_j\cup\{x\})\,d\mu(x).
$$
Indeed the factor $m$ in the conditional sum at $m$ points changes the Poisson
probability to the mean times the probability of $m-1$ points.
Thus the expected number of vertices in $K$ violating any normalized moment
bound with error $3h^{5/4}$ is at most
$C_K\lambda_j\mu(K)\exp(-c'_K\sqrt j)$. A final application of Borel--Cantelli on
a countable compact exhaustion proves \eqref{mom}. No independence across levels
has been used.
\end{proof}

\section{Convergence of the graph energy}\label{sec:convergence}

\subsection{Consistency on smooth functions}
Fix an admissible sequence. Let $\mathcal T$ consist of bounded compactly
supported Borel functions whose sets of discontinuities are $\mu$-null. In finite
volume we also allow sums of these functions and constants. We use pointwise
representatives when sampling. The convergence of measures in
Definition~\ref{samples} implies
\begin{equation}\label{sampling}
              \nn{f[j]}_{2,j}\longrightarrow\nn{f}_2
                   \quad(f\in\mathcal T).
\end{equation}
For the compactly supported part this follows from the continuity-set
form of weak convergence after localization by a continuous cutoff.
The constant part uses convergence of the total masses.

\begin{lemma}\label{cons}
For $\phi\in C_c^\infty(M)$,
$$
 \nn{L_j\phi[j]-(\Delta\phi)[j]}_{2,j}
 +\nn{D_j\phi[j]-|d\phi|[j]}_{2,j}\longrightarrow0 .
$$
\end{lemma}

\begin{proof}
All nonzero terms are supported on a fixed compact neighbourhood of
$\supp\phi$. For $x$ there, and for all its neighbours, the degree estimate
after \eqref{mom} yields
$$
 \frac{1}{\max(d_x,d_y)}=\frac{v_j}{\omega_n h^n}(1+o(h))
$$
uniformly. Diagonal terms in the differences vanish. The error of replacing
these weights by $v_j/(\omega_n h^n)$ in $L_j\phi[j]$ is $o(1)$, since the
differences are $O(h)$ and the row is multiplied by $2(n+2)h^{-2}$.
For the squared gradient the corresponding error is $o(h)$.

In normal coordinates,
$$
 \phi(y)-\phi(x)=h\,d\phi_x(w)+\tfrac12h^2\nabla^2\phi_x(w,w)+O(h^3),
 \quad w=w_x(y).
$$
The first moments are $o(h)$ in \eqref{mom}, and the second moments tend
to $\delta_{\alpha\beta}/(n+2)$. Hence the graph Laplacian tends locally
uniformly to $-\operatorname{tr}\nabla^2\phi=\Delta\phi$ on the sampled points.
For the squared gradient the leading term is $(n+2)|d\phi_x(w)|^2$ under
the normalized sum, giving $|d\phi_x|^2$ in the limit.
Take square roots and use the uniform local mass bounds to conclude.
\end{proof}

\subsection{Functional calculus on the varying spaces}
For the general theory of convergence on varying Hilbert spaces see
Kuwae and Shioya~\cite[Theorem~2.4]{KS}. We give the details needed here.
We say $u_j$ converges strongly to $u\in L^2(M)$ in the sampling sense,
written $u_j\to_* u$, if there exist $f_l\in\mathcal T$ satisfying
$$
 \nn{f_l-u}_2\longrightarrow0,\quad
 \lim_{l\to\infty}\limsup_{j\to\infty}\nn{u_j-f_l[j]}_{2,j}=0.
$$
By \eqref{sampling} such convergence implies convergence of norms.
It is preserved by finite linear combinations, and a diagonal choice of
approximants gives closure under successive uniform approximations.
More explicitly, if $u_j^{(m)}\to_*u^{(m)}$, $u^{(m)}\to u$ in $L^2$ and
$\lim_m\limsup_j\nn{u_j-u_j^{(m)}}_{2,j}=0$, choose a test approximant
for each $m$ with both errors within $1/m$ of zero.

The Laplacian on $C_c^\infty(M)$ is essentially self-adjoint by
completeness~\cite{Str}. For clarity, density of
$(I+\Delta)C_c^\infty(M)$ follows by taking an $L^2$ function orthogonal
to this range. It solves $(I+\Delta)v=0$ distributionally and is smooth by
local elliptic regularity. Test against $\chi^2v$ with a compactly supported
Lipschitz cutoff equal to one on $B(o,R)$, vanishing outside $B(o,2R)$
and with $|d\chi|\le 2/R$. Taking real parts and absorbing the mixed term gives
$$
        \int\chi^2(|v|^2+|dv|^2/2)\,d\mu
            \le 2\int |d\chi|^2|v|^2\,d\mu .
$$
Lipschitz testing follows by local approximation. Letting $R$ increase
shows $v=0$. Applying the bounded resolvent to the dense range gives
the operator core property for the nonnegative self-adjoint Laplacian.

\begin{lemma}\label{sqrt}
For every $\phi\in C_c^\infty(M)$ we have
$\sqrt{L_j}\phi[j]\to_*\sqrt\Delta\phi$.
\end{lemma}

\begin{proof}
If $u_j\to_*u$, then
$\nn{u_j-f[j]}_{2,j}\to\nn{u-f}_2$ for each $f\in\mathcal T$.
Approximate $u$ by $f=(I+\Delta)\phi$ from the dense range above.
By Lemma~\ref{cons} and the resolvent contraction,
$$
 \limsup_j\nn{(I+L_j)^{-1}u_j-\phi[j]}_{2,j}\le\nn{u-f}_2.
$$
The same bound holds for $\nn{(I+\Delta)^{-1}u-\phi}_2$. Thus the resolvents
preserve strong convergence in the sampling sense. Iteration and linearity
give the same conclusion for polynomials in the resolvents. Every continuous
$F$ on $[0,\infty)$ with a finite limit at infinity can be uniformly
approximated by polynomials in $(1+\lambda)^{-1}$. By the spectral theorem
and boundedness of the input norms, $F(L_j)u_j\to_*F(\Delta)u$.

Use this with $F(\lambda)=\min\{\sqrt\lambda,\sqrt B\}$.
The remaining tail on $\phi[j]$ is bounded in norm by
$B^{-1/2}\nn{L_j\phi[j]}_{2,j}$, uniformly small by Lemma~\ref{cons}
as $B\to\infty$. The corresponding continuum tail is at most
$B^{-1/2}\nn{\Delta\phi}_2$. This proves the lemma.
\end{proof}

\subsection{The singularity at zero}
\begin{proposition}\label{energyconv}
If $u_j\to_* f$, then $\mathcal G_j u_j\to_*|\mathcal R f|$.
\end{proposition}

\begin{proof}
First take $u_j=\sqrt{L_j}\phi[j]$ for $\phi\in C_c^\infty(M)$.
Lemmas~\ref{polynomial} and~\ref{cons} give
$$
 \nn{\mathcal G_j u_j-|d\phi|[j]}_{2,j}
 \le\frac{2\sqrt{n+2}}{h\sqrt{j^4+2}}\nn{\phi[j]}_{2,j}+o(1)\longrightarrow0.
$$
The continuum identity is $\mathcal R\sqrt\Delta\phi=d\phi$.
We may add a constant to both inputs in finite volume, by
\eqref{sampling} and Lemma~\ref{polynomial}. There is no need for an
estimate on the smallest positive eigenvalue of the graph.

The set $\sqrt\Delta C_c^\infty(M)$ is dense in $(\ker\Delta)^\perp$.
Indeed the operator core is also a form core, by spectral truncation and
$\sqrt\lambda\le1+\lambda$, and the range of $\sqrt\Delta$ is dense
in that orthogonal complement. The kernel consists of constants in
finite volume and is zero in infinite volume, by connectedness and the
identity of the quadratic form with $\nn{df}_2^2$.
Choose $g=\sqrt\Delta\phi+c$ close to $f$ in $L^2$, with $c=0$ in
infinite volume. By Lemma~\ref{sqrt}, $g_j=\sqrt{L_j}\phi[j]+c\to_*g$.
The contraction for differences gives
$$
 \limsup_j\nn{\mathcal G_j u_j-\mathcal G_j g_j}_{2,j}\le\nn{f-g}_2,
 \quad \nn{|\mathcal R f|-|\mathcal R g|}_2\le\nn{f-g}_2 .
$$
Approximation now proves the assertion. 
\end{proof}

\section{Recovery of the norm}\label{sec:limit}
\subsection{Fixed centres and moving cells}

Fix $k$ with $X_k\ne\varnothing$. Assign each $x\in M$ to a closest centre in $X_k$
if the distance is less than $1/k$, using a fixed ordering to break ties.
The resulting cells $C_k(z)$ are Borel sets with compact closure. Each contains
a ball about its centre and hence has positive volume.

\begin{lemma}\label{cells}
The boundaries of the cells have measure zero. For every $z\in X_k$,
$$
 v_j\#\left(C_{k,j}(z)\mathbin{\triangle}(X_j\cap C_k(z))\right)\longrightarrow0.
$$
\end{lemma}

\begin{proof}
Possible boundaries lie on distance spheres or on bisectors of distinct centres.
A distance sphere has measure zero, since it is covered by the image of a sphere
under the exponential map. To see the assertion for a bisector, suppose it has
positive measure and take a density point where both distance functions are
differentiable. Their differentials agree there, since a differentiable function
vanishing on a set of density one has zero differential. The negative gradient
of each distance function is the initial unit tangent to a minimizing geodesic
to its centre. This follows from the Lipschitz bound and the unit rate of
decrease along the geodesic. Equal initial tangents and equal distances would
force the two centres to coincide.

For vertices $x,y$ in a fixed compact set, every minimizing segment between
them lies in a larger fixed compact ball $K$. Take $\delta_j>0$ with
$\delta_j=o(h)$ bounding the covering radius on $K$. Subdivide a segment
into pieces of length at most $h-3\delta_j$ and move the interior subdivision
points to vertices within $\delta_j$. Consecutive vertices either agree or
are adjacent. Thus, using the least possible number of pieces,
$$
 \dist(x,y)\le h\,\mathrm d_j(x,y)
     \le\frac{\dist(x,y)}{1-3\delta_j/h}+h .
$$
In particular the graph distances after rescaling converge uniformly on
the indicated pairs.

All the cells in question lie in a fixed compact ball, by the lower bound.
Outside any neighbourhood of the spheres and bisectors in this ball, the
finite distance comparisons that decide membership are uniformly strict.
For large $j$ the assignments there agree. Closed neighbourhoods of the
exceptional set in the ball have volume tending to zero as their widths
tend to zero. Vague convergence bounds the upper limit of their $\mu_j$-masses
by their volumes, proving the lemma.
\end{proof}

For $u_j\to_*u$ it follows that
\begin{equation}\label{cellmass}
 v_j\sum_{x\in C_{k,j}(z)}|u_j(x)|^2
       \longrightarrow\int_{C_k(z)}|u|^2\,d\mu .
\end{equation}
Indeed, for a test function in $\mathcal T$, multiplication by the cell
indicator preserves membership in $\mathcal T$. The error in replacing the
fixed indicator by the graph indicator tends to zero in the sampled $L^2$
norm by boundedness and Lemma~\ref{cells}. For general $u_j$ first approximate
in the definition of $\to_*$ and use that restriction has norm at most one.
In particular $v_jm_z\to\mu(C_k(z))$, by testing with a cutoff equal to one
on the compact ball above.

\subsection{The inner limit}

Let $E_k$ average on each $C_k(z)$ and vanish outside their union. For fixed
$a\in\K^{X_k}$ put $f_a=\sum_z a_z\ind_{C_k(z)}$. Lemma~\ref{cells} gives
$u_a\to_* f_a$, with $u_a$ as in \eqref{test}. By Proposition~\ref{energyconv}
and \eqref{cellmass},
$$
 v_j\sum_{x\in C_{k,j}(z)}|\mathcal G_j u_a(x)|^2
        \longrightarrow\int_{C_k(z)}|\mathcal R f_a|^2\,d\mu .
$$
For fixed $k$ both sides are quadratic forms in $a$. Polarization on a
fixed basis gives convergence of all matrix entries, hence uniform convergence
on the Euclidean unit sphere of coefficients. After multiplying numerator
and denominator of \eqref{test} by $v_j^{1/p}$, the limiting denominator is
bounded away from zero on this sphere. We obtain
\begin{equation}\label{coarse}
 \lim_{j\to\infty} A_{k,j}(p)=B_k(p)
  :=\sup_{0\ne f\in\operatorname{ran} E_k}
        \frac{\nn{(E_k|\mathcal R f|^2)^{1/2}}_p}{\nn{f}_p}.
\end{equation}
An empty set of centres gives $E_k=0$ and $B_k(p)=0$.

\subsection{Removing the spatial averaging}

\begin{proof}[Proof of Theorem~\ref{main}]
The operators $E_k$ are contractions on $L^r$ for $1\le r<\infty$, and
$E_k f\to f$ in these spaces. In fact, every compact set is eventually
covered by the cells, by the covering condition at level $k$. Their diameters
are at most $2/k$. For a continuous compactly supported function we have
uniform convergence with supports contained in a fixed compact set. Density
and contractivity give the general case. The cells need not be nested.

Since $p/2\ge1$, contractivity gives $B_k(p)\le\nn{\mathcal R}_{p\to p}$
when the latter is finite. Conversely take $f\in L^2\cap L^p$ and let
$f_k=E_k f$. Then $f_k\to f$ in both spaces. In particular
$$
\begin{aligned}
 \nn{E_k|\mathcal R f_k|^2-|\mathcal R f|^2}_1
 &\le(\nn{f_k}_2+\nn{f}_2)\nn{f_k-f}_2
       +\nn{E_k|\mathcal R f|^2-|\mathcal R f|^2}_1\\
 &\longrightarrow0.
\end{aligned}
$$
Pass to a subsequence realizing the lower limit of $B_k(p)$ and then to
a further subsequence with almost everywhere convergence of the averaged
squares. Fatou's lemma and \eqref{coarse} give, for $f\ne0$,
$$
 \nn{\mathcal R f}_p
 \le\liminf_k B_k(p)\,\nn{f}_p .
$$
Consequently $\lim_k B_k(p)=\sup_k B_k(p)=\nn{\mathcal R}_{p\to p}$,
also when the norm is infinite. This proves \eqref{formula} for all
admissible sequences. Proposition~\ref{random} furnishes a single event
of probability one on which this deterministic proof applies to every
exponent and both scalar fields.
\end{proof}

\subsection{Scope of the formula}
The polynomial degree $j^4$ in \eqref{operators} can be replaced by any
sequence of positive integers $m_j$ with $h_j\sqrt{m_j}\to\infty$.
Only the error term in Lemma~\ref{polynomial} changes, with $m_j+2$ in
place of $j^4+2$. This flexibility concerns the spectral approximation.
The spatial limit in \eqref{coarse} still keeps $k$ fixed. The proof gives
no bound on the norm of the polynomial test on arbitrary fine graph inputs
in $L^p$ for $p>2$.

For example, in the setting of~\cite{CCH} described in the introduction,
with all ends Euclidean and at least two ends, $n\ge3$, for each fixed
$2\le p<n$ the inner limits in \eqref{formula} are bounded uniformly in $k$.
For each fixed $n\le p<\infty$ they tend to infinity with $k$.
In both cases every fixed $k$ gives a finite inner limit. For a disconnected
manifold one takes the supremum of the answers on the components, by the
direct sum decomposition of the differential and the Laplacian.
Zero-dimensional components contribute zero.

\section{Tests on separate graphs}\label{sec:separate}

\subsection{A test with one root}
The preceding proof allows us to dispense with the identification of old
vertices. In this section we assume only the three conditions of
Definition~\ref{samples}, with no nesting. Write $\rho_j=h_j\mathrm d_j$
and set $\chi(t)=\max(0,\min(1,t))$, with $\chi(+\infty)=1$ and
$\chi(-\infty)=0$. For a vertex $x$ and a nonempty set $Z$ of vertices put
$$
 w_k(x,Z)=\chi\left(k+1-\max_{z\in Z}\rho_j(x,z)\right)
          \chi\left(2k\min_{z\ne z'\in Z}\rho_j(z,z')-1\right).
$$
The minimum over an empty family is $+\infty$.
Let $A_{k,j}(p;Z)$ be \eqref{test} with centres $Z$ in place of $X_k$,
still using radius $1/k$. To make the prescription invariant under relabelling,
take the largest value over all tie assignments. Set
\begin{equation}\label{root}
 U_{k,j}(p;x)=\max_{\varnothing\ne Z\subset X_j} w_k(x,Z)A_{k,j}(p;Z).
\end{equation}
All these operations involve only adjacency, $k,j,p$ and the root $x$.

\begin{theorem}\label{rooted}
Suppose $x_j\in X_j$ tends to $x\in M$. For every $2\le p<\infty$ the
finite limits $U_k(p;x)=\lim_j U_{k,j}(p;x_j)$ exist. Moreover
$$
 \lim_{k\to\infty}U_k(p;x)=\sup_{k\ge1} U_k(p;x)=\nn{\mathcal R}_{p\to p}.
$$
\end{theorem}
\begin{proof}
The continuum version of \eqref{root} is the supremum over nonempty finite
$Z\subset M$, with $\rho_j$ replaced by $\dist$ and the quotient computed by
\eqref{coarse} on the cells with centres $Z$. Call this quantity $V_k(p;x)$.

For fixed $k$ a set with positive weight lies in a ball of radius $k+1$
about the root. For $x_j\to x$ all such vertices lie in a fixed compact ball
by the lower distance bound in Lemma~\ref{cells}. The upper distance bound
there shows that their mutual manifold distances exceed $1/(3k)$ for large
$j$. Compactness bounds the cardinalities. Thus, on a subsequence, the
number of centres is constant and after enumeration the centres converge
to distinct limits.

For such a subsequence all cells lie in a larger fixed compact ball.
Lemma~\ref{cells} works with moving centres, since the scaled distances
to them converge uniformly there to distances to the limiting centres
at the sampled points. The exceptional spheres and bisectors now refer
to the limiting configuration. This works for every sequence of tie
assignments. Equation~\eqref{cellmass} and the finite dimensional argument
in \eqref{coarse} therefore give convergence of the quotients. The proof
of Proposition~\ref{energyconv} used only the three sampling conditions.
The weights converge by continuity, even if one factor tends to zero.

Apply this argument to maximizers on a subsequence realizing the upper
limit. We may take sets of positive weight since $\{x_j\}$ has weight one.
This gives a finite upper limit at most $V_k(p;x)$. Conversely each fixed
finite configuration of positive weight can be approximated by sampled
vertices by the covering condition. Its weighted quotient is a lower bound
for the lower limit. Hence $U_k(p;x)=V_k(p;x)<\infty$.
The same compactness argument for continuum configurations proves that
$x\mapsto V_k(p;x)$ is continuous. For the corresponding cell integrals
one uses almost everywhere convergence of the indicators on a fixed compact
set, followed by $L^2$ continuity of $\mathcal R$ on the simple inputs.

Jensen's inequality bounds every continuum quotient by the operator norm.
For the reverse inequality take a maximal $1/k$-separated set in the
closed ball of radius $k$ about $x$, with separation defined by $\ge1/k$.
It is finite, its weight is one and the open $1/k$-balls cover the closed
ball. Its cell averages converge strongly to the identity as in the
proof of Theorem~\ref{main}. The Fatou argument there gives the lower
bound for $\liminf_k V_k(p;x)$.
\end{proof}

\subsection{Two ways to remove the root}
For finite volume, average the truncated tests over all vertices. We have
\begin{equation}\label{average}
 \lim_{k\to\infty}\lim_{j\to\infty}
 \frac{1}{\# X_j}\sum_{x\in X_j}\min\{k,U_{k,j}(p;x)\}=\nn{\mathcal R}_{p\to p}.
\end{equation}
Empty graphs can be assigned value zero throughout. For fixed $k$ the
convergence in Theorem~\ref{rooted} is uniform at sampled points in each
compact set by the sequential criterion and continuity of $U_k(p;\cdot)$.
Vague convergence and convergence of the total masses give tightness.
Thus the inner limit in \eqref{average} is the integral of
$\min\{k,U_k(p;\cdot)\}$ against normalized volume. Fatou's lemma and
the pointwise upper bound by the operator norm prove \eqref{average}.

There is also a sampling rule on every complete manifold that records the
location of a base point in the degrees. We distinguish the information
needed in sampling from the information used in testing.
Let $\psi(y)=\max(0,1-\dist(o,y))$, $h=1/j$ and $\lambda_j=j^{n+3}$.
At level $j$ take a Poisson sample on $B(o,j)$ with intensity
$$
             \lambda_j(1+h^{9/8}\psi)\,d\mu .
$$
Form the proximity graph and compute $d_y$ including the vertex itself.
In one simultaneous step remove all vertices $y$ outside $B(o,1)$ for which
$$
             d_y>\lambda_j\omega_n h^n(1+h^{9/8}/2).
$$
Keep the induced graph on the remaining vertices. No marks or identifications
between levels are retained.

\begin{corollary}\label{unmarked}
For this sampling rule let $V_j$ be the set of vertices of largest
degree in the retained graph. Almost surely for all $2\le p<\infty$,
$$
 \lim_{k\to\infty}\lim_{j\to\infty}\max_{x\in V_j}U_{k,j}(p;x)
                         =\nn{\mathcal R}_{p\to p}.
$$
\end{corollary}
\begin{proof}
In Proposition~\ref{random} the intensity changes by a relative $O(h^{9/8})$.
With $v_j=1/\lambda_j$ the mass and covering conclusions are unchanged.
All moment expectations after normalization change by $O(h^{9/8})=o(h)$,
while the concentration bounds still give errors $O_K(h^{5/4})$ almost
surely on fixed compact sets. For the degree, the Lipschitz property of
$\psi$ and the normal volume estimate give the more precise initial bound
$$
 d_y/(\lambda_j\omega_n h^n)=1+h^{9/8}\psi(y)+O_K(h^{5/4}).
$$
Consequently on each fixed compact set no vertices are removed for large
$j$. Applying this also to a compact neighbourhood preserves the local
moments. In finite volume the total masses converge by vague convergence
and the upper bound by the initial masses.

There are vertices tending to $o$, and their relative degree excess divided
by $h^{9/8}$ tends to one. Outside the unit ball that ratio is at most
$1/2$ after removal. Inside the ball the displayed estimate still holds
for large $j$. Since $\psi$ has a unique maximum at $o$, every sequence
of vertices of largest degree tends to $o$. Apply Theorem~\ref{rooted}.
\end{proof}

\subsection{Failure of the diagonal limit}
Even for $M=\R$ there are nested admissible samples for which
$A_{j,j}(p)\to\infty$ for every $p>2$. This illustrates the effect of
vertices escaping all compact sets. We make no such assertion for the
Poisson samples of Theorem~\ref{main}.

For large $j$ carry out the deterministic construction on $(-j+1,j-1)$
instead of $(-j,j)$, keeping the old points. Add two cliques of $q=j$
vertices each, joined by a single edge. In coordinates
$r=(y-j+1/2)/h$ take the bridge endpoints at $3/4$ and $3/2$. Put the
other vertices in the two intervals of radius $1/20$ about $0$ and $9/4$,
respectively, all distinct. The threshold in these coordinates is one.
The two cliques form a component disjoint from the rest of the graph.
For large $j$ they lie in $(-j,j)$. They leave each compact set, and the
old points at the next stage are included in the old mass bound. Thus all
three local sampling conditions hold.

Put $u=1$ on the ordinary vertices of the left clique and $u=1-t$ at its
bridge endpoint. Take opposite values on the right and zero elsewhere.
For the smaller root $t$ of $t^2-(q+2)t+2=0$ this gives $S_j u=su$, where
$$
 1-s=\frac{t}{2(q+1)}\sim q^{-2}.
$$
Indeed the two left values of $(I-P_j)u$ are $t/(q+1)$ and
$(2-(q+1)t)/(q+1)$. The bound for $b_j$ in Lemma~\ref{polynomial}
gives $1-b_j(s)=O(q^{-1})$, so the polynomial in \eqref{operators} has
value asymptotic to $q$ at $s$. The bridge edge alone gives
$\mathcal G_j u\ge c\sqrt q$ at both endpoints for an absolute $c>0$.
When $k=j$ all groups are singletons. Hence
$$
 A_{j,j}(p)\ge c q^{1/2-1/p}.
$$
On the line the transform agrees up to sign with the Hilbert transform
$H$. For real Schwartz $f$ the function $F=f+iHf$ has only positive
frequencies. Its Fourier transform is in $L^1\cap L^2$, so $F^2\in L^2$
also has only positive frequencies by convolution. Plancherel gives
$\int F^4=0$. Taking real parts and using Cauchy--Schwarz yields
$\|Hf\|_4^4\le6\|f\|_4^2\|Hf\|_4^2$. Density and separation of real
and imaginary parts give boundedness on $L^4$. Thus at $p=4$ the
diagonal test can diverge for a bounded transform.

\Needspace{23\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}